\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=25mm,bottom=24mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,booktabs,microtype,xcolor,fancyhdr}
\usepackage[scaled=.90]{helvet}

\usepackage{hyperref}
\definecolor{navy}{HTML}{182E42}
\definecolor{sea}{HTML}{00645D}
\hypersetup{colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,
 pdftitle={The three-letter threshold for same-alphabet class P generation},pdfauthor={Eli Katz},
 pdfsubject={Combinatorics on words, palindromic substitutions and subshifts}}
\newcommand{\Lang}{\mathcal L}
\newcommand{\rev}[1]{\widetilde{#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\head}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\RR}{\mathcal R}
\newcommand{\II}{\mathbb Z}
\newcommand{\Pc}{\mathcal{C}}
\newcommand{\eps}{\varepsilon}
\newcommand{\id}{\mathrm{id}}
\title{\color{navy}\bfseries The three-letter threshold for\\same-alphabet class P generation}
\author{Eli Katz}
\date{27 December 2026}
\begin{document}
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{4pt}
\setlength{\belowdisplayshortskip}{4pt}
\vspace*{-14mm}
{\let\newpage\relax\maketitle}
\thispagestyle{plain}
\vspace{-7pt}
\begin{abstract}
Three is the least alphabet size for which a palindromic primitive substitution subshift can fail to have an extended class P generator on the same alphabet. Tan settled the binary case and Graham gave a five-letter counterexample. We construct infinitely many aperiodic examples for each $d\ge3$. A nonzero morphism that maps one family language into another and is conjugate to class P on its surviving letters must be the identity, and both parameters must agree. Each example is nevertheless topologically conjugate to an explicit class P system with the same alphabet and incidence matrix. For this pair we classify all conjugacies and all determining intervals. The minimum symmetric coding radius is $d-2$ in both directions. A different target admits radius one for $d\ge5$. The two main theorems and the alphabet threshold have been checked in Lean~4.
\end{abstract}

\section{A three-letter example}
Hof, Knill and Simon \cite[p.~153, Remark~3]{hks} asked whether all palindromic primitive substitution subshifts arise from extended class P. We ask for equality of subshifts on the given letters. Graham \cite[Theorem~2]{graham} obtained a negative answer on five letters and left sizes three, four and greater than five open. His proof uses a palindromic recoding, reflection and squares. We adapt his strategy. A binary marker forces a unique point at a prescribed reflection centre. Descent of square prefixes then forces the images of individual letters, even with erasure.

On $\{0,u,v\}$ let $B=uuvvuu$. Consider two substitutions that differ only by a cyclic rotation of the image of $0$.
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
\toprule
 i & s(i)&t(i)\\ \midrule
 0&B^4\,00\,B^2\,00&B\,00\,B^4\,00\,B\\
 u&0&0\\
 v&B&B\\ \bottomrule
\end{array}
\]
Every image under $t$ is a palindrome. The two rules have the same letter counts, yet $0B0$ occurs for $t$ and is forbidden for $s$. Our main result excludes \emph{every} extended class P generator for the subshift of $s$, without any bound on image lengths.

There is a third rule. In every image of $t$, replace each displayed $B$ by $D=vuuuuv$. The result $H$ also has palindromic images. The subshifts of $s$ and $H$ differ, but each can be recovered from the other by inspecting one neighbour on either side. This distinction between labelled equality and local recoding persists for every $d\ge3$.

These examples admit the relaxed two-map description of \S6. The binary example of \cite{katz} addresses a different question and excludes even that description in the primitive setting.

\newpage
\section{Statement and scope}
All alphabets are finite and nonempty. Write $\rev w$ for reversal and $\eps$ for the empty word. A substitution $s:A^*\to A^*$ acts by concatenation and may erase letters. It is primitive if some positive power sends each letter to a word containing all letters. Let $\Lang(s)$ consist of the contiguous factors of all $s^n(i)$ for $i\in A$ and $n\ge0$, including $\eps$. For a sequence $x$ write $\Lang(x)$ for its factors. Set $X_s=\{x\in A^{\mathbb Z}:\Lang(x)\subseteq\Lang(s)\}$. A subshift is palindromic if its points collectively contain arbitrarily long palindromes. A rule is growing if $\min_i |s^n(i)|\to\infty$. Equality means equality of sets of labelled sequences.

In class P, $f(i)=p q_i$ for palindromes $p,q_i$, possibly empty, with $p$ independent of $i$. Extended class P also allows $f(i)=q_i p$ uniformly. A conjugacy step means $f(i)t=tg(i)$ for every $i$ and a common finite $t$, or the equation with $f,g$ interchanged. It preserves all letter counts in each image.

Let $\Pc$ consist of morphisms $f:A^*\to D^*$ whose restriction to letters with nonempty images reaches class P by finitely many conjugacy steps, possibly none. This includes moving a common suffix $p$ to the front. Extend each step by $\eps$ on erased letters, where the equation holds automatically. The all-erasing map $0$ lies in $\Pc$ vacuously, with $p=\eps$ on the empty surviving set.

\begin{theorem}\label{main}
For integers $d\ge3$ and $j\ge2$ there are primitive substitutions $s_{d,j}$ on $A_d=\{0,u,v_1,\ldots,v_{d-2}\}$ with $L_{d,j}=\Lang(s_{d,j})$ such that
\begin{enumerate}\setlength{\itemsep}{2pt}
\item $X_{s_{d,j}}$ is nonempty and has no periodic point. Each point has language $L_{d,j}$ and contains arbitrarily long palindromes.
\item For $d'\ge3$, $j'\ge2$, every morphism $f:A_d^*\to A_{d'}^*$ satisfies
\[
  f\in\Pc,\qquad f\ne0,\qquad f(L_{d,j})\subseteq L_{d',j'}
   \quad\Longrightarrow\quad d=d',\quad j=j',\quad f=\id.
\]
\item If $F$ is a substitution on $A_d$ and $F^m\in\Pc$ for some $m\ge1$, then both
$\Lang(F)\ne L_{d,j}$ and $X_F\ne X_{s_{d,j}}$.
\end{enumerate}
\end{theorem}

\noindent\textbf{Compositions.}
The class $\Pc$ is closed under composition. Conjugacy steps persist under composition on either side and preserve the surviving letters. Compare \cite[Lemma~2.5 and Proposition~2.7]{hvz}. Use class P representatives on surviving letters. For $gf\ne0$, restrict to inputs surviving $gf$, delete from $f$-images each letter erased by $g$, and restrict $g$ to its surviving inputs. Deletion preserves palindromes. After deletion write the nonerasing maps as $f(i)=p u_i$, $g(b)=q v_b$. For any palindrome $w$, $g(w)q$ is a palindrome. If $p=\eps$, taking off the initial $q$ of $g(u_i)$ leaves a palindrome, so $gf$ is in class P. Otherwise write $g(p)=qR$ with $R$ palindromic by the same argument. Now $gf(i)q=qR\,g(u_i)q$, giving the class P conjugate $i\mapsto R\,g(u_i)q$ even when $u_i=\eps$. Restore erasures.

\smallskip
\noindent\textbf{Sharp threshold.}
A growing primitive substitution with palindromic subshift but no growing primitive extended class P generator on the same alphabet exists exactly for $d\ge3$. The examples grow by primitivity. For the converse, a primitive binary rule has a power fixing a ray, by a cycle of the first-letter map. Every legal block occurs in all sufficiently high iterates of every letter, so this ray and the power have the original language. The binary result is due to Tan \cite[Theorem~4.1]{tan}. In the aperiodic case that power is acyclic (common word powers would give periodicity), and it or its square has a class P conjugate preserving primitivity and language \cite[Lemma~14 and Corollary~34]{lp}.

For a periodic ray of period $k$, the first and last $k$ symbols of a palindrome of length at least $2k$ are reversals and cyclic rotations. Thus a period $ab$ satisfies $\rev{ab}=ba$, so both $a,b$ are palindromes. By primitivity $ab$ contains both letters. Sending both to $ab$ gives a growing primitive rule with the periodic language \cite[Theorem~13]{abcd}. On one letter use doubling.

\newpage
\section{Two alphabets for the same language}
Fix $d,j$ and suppress the indices. Put $r=d-2$ and define
\[
 W=\begin{cases}
 v_1 & r=1,\\
 v_1\cdots v_r\,v_r\cdots v_1 & r>1,
 \end{cases}
 \qquad
 V=\begin{cases}
 1 & r=1,\\
 1\,0^{4(r-1)}1 & r>1 .
 \end{cases}
\]
Here $W$ is a word on the visible alphabet, and $V$ uses the auxiliary binary alphabet $\{0,1\}$. Set $K=|W|$ and
\[
 B=uu\,WW\,uu,\qquad e(0)=0,\qquad e(1)=B,\qquad Q=1^{2j}.
\]
Use the following binary substitution $h$ and visible substitution $s=s_{d,j}$.
\begin{align*}
 h(0)&=V\,00\,Q\,00\,V, & h(1)&=V\,0000\,V,\\
 s(0)&=e(Q\,00\,VV\,00), & s(u)&=0,\\
 s(v_1)&=B, & s(v_i)&=00\quad(2\le i\le r).
\end{align*}
The case $d=3,j=2$ gives the opening example. For $d=4$ one has $W=v_1v_2v_2v_1$ and $V=100001$. The doubling of the middle letter matters for erasures. With $W=v_1v_2v_1$ instead, the map $v_1\mapsto\eps$, $v_2\mapsto W$ fixing $0,u$ would preserve both tiles $0,B$ and thus the entire visible word.

Each $h$-image contains both letters and is an even palindrome. Put $c=V00$ and $R=00\,VV\,00$. Since $s(W)=e(V)$, we have $s(B)=e(R)$. The image $s(0)$ and the word $s^2(v_1)=e(R)$ contain every letter. All first images except $s(v_1)$ contain $0$, so every second image contains every letter.

The identities $cQR=h(0)c$ and $cR=h(1)c$ give, first on letters and then by concatenation,
\begin{equation}\label{bridge}
 e(c)\,s(e(w))=e(h(w))\,e(c)\qquad(w\in\{0,1\}^*).
\end{equation}
Place the origin at the gap before position zero. In a two-sided image, the bar separates images of letters to its left from those to its right. Take the nested limit
\[
 y=\lim_{n\to\infty} h^n(1)\mid h^n(1),\qquad x=e(y).
\]
Since $h(1)$ starts and ends in $1$, the limit exists and $h(y)=y$. Both $y$ and $x$ are symmetric about the indicated gap. Every factor of $x$ lies in some $e(h^n(11))$. Since each $h^2(i)$ contains $11$, this factor occurs in each $e(h^{n+2}(i))$. These two finite words tile $x$, proving uniform recurrence, i.e. bounded gaps for each factor. The same argument works for $y$.

Write $T$ for the left shift. Equation~\eqref{bridge} gives $s(x)=T^{|e(c)|}x$. Indeed, on longer and longer right prefixes the equation removes $e(c)$ from the beginning. On left suffixes it appends $e(c)$ at the gap. As $s$ maps translates of $x$ to translates of $x$, all its iterated letter images occur in $x$. Conversely, uniform recurrence places every factor of $x$ in every sufficiently long block, in particular in some $s^n(0)$. Thus $\Lang(s)=\Lang(x)$.

It follows that $X_s$ is the orbit closure of $x$ and every point in it has this language. Indeed, each window of a point of $X_s$ agrees with one in a translate of $x$, and the bounded-gap property passes to limits. The central windows give arbitrarily long palindromes. Aperiodicity is proved next.

\newpage
\section{Reflection and square prefixes}
Let $Y$ be the orbit closure of $y$. A tile for $h$ or $e$ is the image of a single letter. A cut is a gap between tiles. We record how to recognise the cuts.

\smallskip
\noindent\textbf{Binary tiles.}
The $h$-images form a prefix code, since the letters immediately after their common prefix $V00$ differ. Both start in $10$ and end in $01$. The marker $01\mid10$ identifies the cuts exactly. Indeed a maximal run of exactly two ones occurs at each boundary. All other runs of ones have length $2j\ge4$ or, when $r>1$, length one. The largest and smallest lengths of maximal zero runs are $Z=\max\{4,4(r-1)\}$ and $2$, respectively. The right half of $y$ starts in $1\,0^Z1$. Both tiles occur there. The excluded value $j=1$ makes $Q=11$ imitate a cut.

\smallskip
\noindent\textbf{Visible tiles.}
The words $0,B$ also form a prefix code. Cuts are the gaps touching a zero and the midpoints of maximal runs $u^4$. All other maximal $u$-runs have length two. A maximal string consisting of $v$-letters has length exactly $2K$.

\begin{lemma}\label{axis}
In $Y$ and $X_s$ every reflection axis lies at a gap. The only points symmetric about the origin gap are $y$ and $x$, respectively.
\end{lemma}
\begin{proof}
Every point of $Y$ has an $h$-tiling with label sequence in $Y$. Approximate it by translates of $h(y)$, pass to a subsequence with fixed offset in the tile containing position zero and take a limit of the corresponding translates of the label sequence. The same compactness argument supplies an $e$-tiling over $Y$ for every point of $X_s$.

Both cut rules are invariant under reflection. As the tiles for each rule are distinct palindromes, reflection preserves tile labels. An axis inside a tile fixes that tile and gives a letter-centred axis in the label sequence. An axis at a cut gives a gap axis there.

In $Y$ a letter-centred axis is impossible because a fixed tile of even length has its centre at a gap. An interior gap axis would give a letter-centred axis in $Y$, also impossible. A gap axis must therefore be a cut at every successive level of decoding. Each $h$-tile begins and ends in $1$, so the blocks $h^n(1)\mid h^n(1)$ are forced for every $n$. In $X_s$ any interior axis would again give a letter-centred axis in $Y$. An axis at a cut forces the label sequence $y$ there, giving $x$.
\end{proof}

\begin{lemma}\label{square}
For a nonempty palindrome $P$, the square $PP$ cannot begin the right half of $y$. It begins the right half of $x$ exactly when $P=u$.
\end{lemma}
\begin{proof}
Suppose the binary ray has such a square and take a shortest root. It cannot have length one, so it starts in $10$ and ends in $01$. The middle of $PP$ is a cut by the marker $01\mid10$, and the ray starts at a cut. Thus $P=h(U)$, and the second copy starts at a cut. The prefix code forces the same parsing to its end. Since $h$ is injective with palindromic images, $U$ is a palindrome. Now $UU$ begins the same ray since $h(y)=y$, contradicting minimality.

For $x$ a root containing a non-$u$ starts and ends with exactly two $u$'s. The middle of $PP$ bisects a maximal $u^4$. The same decoding with $e$ gives a forbidden binary square. The initial run $uu$ leaves just $P=u$.
\end{proof}
The root condition matters. At $d=4$, $h(1)$ begins with $(10000)^2$. Thus $e(h^n(10000))$ gives square roots of unbounded length at the start of the visible ray. None is palindromic by Lemma~\ref{square}. The first is $B\,0000$.

If $x$ were periodic, the period just left of the gap would be both the reverse and a copy of the period on the right. This gives a square with a palindromic root containing a non-$u$, which is impossible. A point of period $k$ with the same language would force $x_i=x_{i+k}$ for every $i$, by considering all factors of length $k+1$. This proves part~1.

\newpage
\section{Rigidity across the family}
Use primes for the target parameters and words. Assume $0\ne f\in\Pc$ and $f(L_{d,j})\subseteq L_{d',j'}$. The image $f(x)$ exists on both sides because a surviving letter occurs with bounded gaps. Every finite segment lies in the image of a factor, so $f(x)\in X_{s'}$.

\smallskip
\noindent\textbf{Centring the image.}
If $f(i)t=tF(i)$ on letters, it holds on words. Letting the two halves grow as in \eqref{bridge} gives $F(x)=T^{|t|}f(x)$. Thus every conjugacy step keeps the image in $X_{s'}$. We can work with a representative $b$ satisfying $b(i)=p q_i$ on the surviving letters.

For each symmetric window $w$ of $x$ about the origin gap, $b(w)p$ is a palindrome. Erased letters simply drop out, and the next surviving image supplies the final $p$. Indeed the nonempty images give the alternating product $p q_{i_1} p\cdots p q_{i_k} p$ after appending $p$, with $i_1\cdots i_k$ palindromic. The two halves of $w$ have images of equal length. As the windows grow, this exhibits a reflection axis of $b(x)$ at distance $|p|/2$ to the right of the gap. Lemma~\ref{axis} forces $|p|$ even. We adapt the centring argument in the proof of \cite[Theorem~13]{abcd}. Write $p=z\rev z$ and put
\[
 g(i)=\rev z\,q_i z \quad\text{on surviving letters},\qquad
 g(i)=\eps\quad\text{otherwise}.
\]
Then $b(i)z=zg(i)$ and $g(x)$ is centred at the origin gap. Lemma~\ref{axis} gives $g(x)=x'$. All letter images of $g$ are palindromes. In particular $J=g(W)$ is a palindrome.

\smallskip
\noindent\textbf{The letter $u$ survives.}
If $g(u)\ne\eps$, its square starts the target ray because $x$ starts in $uu$, so $g(u)=u$ by Lemma~\ref{square}. Suppose $g(u)=\eps$. If also $J=\eps$, only $g(0)$ can contribute and the output is periodic. Otherwise $J^2$ starts the target ray and Lemma~\ref{square} gives $J=u$. But $2j\ge4$ ensures that $B^4$ occurs in $x$, and we would have
\[
                     g(B^4)=(J^2)^4=u^8 .
\]
This exceeds the maximum of four in $x'$. Hence $g(u)=u$.

\smallskip
\noindent\textbf{The whole block is forced.}
Compare $uu\,JJ\,uu$ with the initial $uu\,W'W'\,uu$. If $|J|<K'$, a $u$ arrives too early. If $|J|>K'$, the first $K'+1$ letters of $J$ are $v$-letters. So are its last $K'+1$ by symmetry, making the junction in $JJ$ longer in $v$-letters than $2K'$. Thus $J=W'$ and $g(B)=B'$.

\smallskip
\noindent\textbf{Recovering the indices.}
The rays start in $B0^Z B$ and $B'0^{Z'} B'$, so $g(0)$ cannot be empty. If it contains a nonzero letter, its first such letter forces $Z'$ initial zeros and hence $Z'$ terminal zeros. Then $g(00)$ contains too many consecutive zeros. Thus $g(0)=0^m$ with $m\ge1$. Decoding the right ray by $\{0,B'\}$ sends each source binary $1$ to $1$ and each $0$ to $0^m$. Every maximal zero run is thus multiplied in length by $m$. The minimum on each side is two, so $m=1$.

The binary rays now coincide. Their longest run of ones gives $2j=2j'$. The factor $010$ occurs exactly for $r>1$, inside $h(1)$ in that case. For $r>1$ the maximum zero run is $4(r-1)$. Hence $r=r'$ even in the ambiguous case $Z=4$.

\smallskip
\noindent\textbf{Recovering the letters.}
We now have $g(W)=W$. For $r=1$ this fixes $v_1$. For $r>1$ each $v_i$ occurs twice in $W$. A palindromic image of length at least two repeats its endpoint, contributing at least four copies of the same letter to $W$, an impossibility. Thus every image has length at most one. Equality of total lengths forces length one throughout, and the order in $W$ fixes each $v_i$. We obtain $g=\id$. The original $f$ has the same letter counts in every image as $g$, so $f=\id$ as well. This proves part~2.

\newpage
\section{Consequences for generators}
\noindent\textbf{Completion of Theorem~\ref{main}.}
Suppose $\Lang(F)=L_{d,j}$ or $X_F=X_s$, and take $m\ge1$ with $F^m\in\Pc$. If $F^m$ is zero, the lengths of all iterated images are bounded, ruling out either equality. Otherwise $F^m(x)$ exists on both sides by recurrence. Under either hypothesis every factor $w$ of $x$ lies in some $F^n(i)$, so $F^m(w)$ lies in $F^{n+m}(i)$. This gives $F^m(x)\in X_F$.

Thus $F^m(x)\in X_s$, directly under subshift equality and by definition under language equality. Each $F^m(w)$ occurs in $F^m(x)$, so part~2 gives $F^m=\id$. All iterated image lengths are then bounded by those of the first $m$ iterates, a contradiction. This proves part~3. Applying part~2 to the identity distinguishes all $j$ for fixed $d$. \hfill$\square$

\head{A rotation}
Move the terminal $e(V00)$ of $s(0)$ to the front. This gives $t(0)=e(h(0))$ and leaves the remaining images unchanged. All images are palindromic. The incidence matrix is unchanged, so $t$ is primitive. A concrete separator for all $d,j$ is
\[
                 e(0\,h(0)h(0))\in\Lang(t)\setminus\Lang(s).
\]
Indeed $t(0)$ begins with $B00$, and $t(B)$ ends in $0$, giving this factor in $t^2(0)$. In $x$ the initial zero would align the visible parsing. In the decoded word the middle $01\mid10$ forces an $h$-cut. Reading backwards, the suffix code forces the complete tile $h(0)$ on the left, yet no tile ends in the preceding $0$. For $d=3$ the shorter separator $0B0$ follows from the absence of $010$ and the prefix $B00$ of $t(0)$.

\head{A second generator outside the class}
Let $\bar s(i)=\rev{s(i)}$. Induction gives $\bar s^n(i)=\rev{s^n(i)}$. Since $x$ is symmetric, its language is closed under reversal. Hence $\Lang(\bar s)=\Lang(s)$, although $\bar s(0)$ starts in $0$ and $s(0)$ in $u$. Both substitutions preserve the language and neither has a positive power in $\Pc$.

\head{Three formulations}
Labb\'e's ternary example \cite{labbe} obstructs a specified fixed word. Its second shift has a class P generator \cite[p.~4 of the preprint]{hvz}. Labb\'e also proposed testing erasing morphisms on their surviving letters \cite[\S4]{labbe}. Here $s^2(0)$ starts in $0$. The resulting fixed ray has language $L_{d,j}$, so part~2 excludes every nonidentity member of $\Pc$ fixing it.

Use the terminology of Labb\'e and Pelantov\'a \cite[pp.~2--3 of the preprint]{lp} with the generated languages of \S2. Version~2 fails by part~3 since $\Lang(s^2)=\Lang(s)$. Even the primitive form of Version~3 holds. The right half of $y$ is fixed by $h$, and its $e$-image has the required language by recurrence. Both maps have palindromic images. This image starts in $u$, the $s^2$-fixed ray in $0$. Graham observed the separation for nonerasing competitors \cite[p.~2]{graham}. The two-map approach goes back to Harju, Vesti and Zamboni \cite{hvz}. The positive result for codings of nondegenerate symmetric three-interval exchanges \cite{mps} concerns a special ternary family.

For nonerasing competitors, Graham's Theorem~2(c) excludes suitable powers and (d) forces extended class P self-maps to have length-one images. Theorem~\ref{main} compares distinct members, permits erasures and forces literal identity.

\head{Letter projections}
If $X_F$ on $n$ letters projects onto $X_s$ by a letter map and $F^m\in\Pc$ for some $m\ge1$, then $n>d$. Every target letter occurs. At $n\le d$ the map would be a bijection, transporting the rule and conjugacy chain to $A_d$ in contradiction to part~3.

\head{Extra letters without projection}
Even literal equality $X_F=X_s$ inside a larger full shift is impossible under the same power hypothesis. Indeed $X_F=X_s$ has no periodic points, so $x$ contains growing letters on both sides \cite[Corollary~4.5 of the preprint]{bpr}. Hence $F^m(x)$ exists on both sides and belongs to $X_s$. The restriction of $F^m$ to $A_d$ has outputs on $A_d$ and lies in $\Pc$ by restricting inputs and deleting extra output letters throughout the chain. Part~2 makes this restriction the identity, contradicting growth.
\newpage
\section{A class P system with the same dynamics}\label{sec:dyn}
A topological conjugacy is a shift-commuting homeomorphism. Its symbol at zero depends on a finite input window by continuity and compactness. Write $(Tz)_i=z_{i+1}$ and use $\operatorname{rad}$ for the least $R\ge0$ allowing the window $[-R,R]$. Put $(\RR z)_i=z_{-1-i}$, reflection in the origin gap. Keep $r=d-2$ and define
\[
  B=(uuW)(Wuu),\qquad D=(Wuu)(uuW),\qquad E(0)=0,\quad E(1)=D.
\]
Thus $D=Wu^4W$ exchanges the two halves of $B$. On the original alphabet put
\[
 H(0)=E(h(0)),\quad H(u)=0,\quad H(v_1)=D,\quad H(v_i)=00\ \ (2\le i\le r).
\]

\begin{theorem}\label{dynamics}
The primitive class P rule $H$ has the incidence matrix of $s$. Although $X_s\ne X_H$, exchanging aligned $B$ and $D$ tiles and fixing $0$ gives a conjugacy $\Phi:X_s\to X_H$. Put $\Psi=\Phi$ or $\Phi^{-1}$. In the corresponding direction every continuous injective shift-commuting map is a conjugacy $T^k\Psi$ for a unique $k\in\II$. Only $\Psi$ commutes with $\RR$. Moreover
\[
 \operatorname{rad}(T^k\Psi)=
 \begin{cases}
 2 & r=1,\ |k|=1,\\
 \max\{r,|k|\}&\text{otherwise}.
 \end{cases}
\]
The minimum over all conjugacies for this pair is $d-2$ in each direction. More precisely a finite integer interval $[L,U]$ determines $(T^k\Psi)(z)_0$ exactly when $L\le k\le U$ and, with $m=k-L$ and $n=U-k$,
\[
\begin{cases}
m+n\ge 2r & (r\ge2),\\
\min(m,n)\ge1\ \text{or}\ \max(m,n)\ge3 & (r=1).
\end{cases}
\]
\end{theorem}

The target matters. In \S10 we change it and obtain a smaller radius for $d\ge5$. The map $\Phi$ acts on points, whereas $\Pc$ compares morphisms by word equations.

\head{Construction}
Every $H$-image is palindromic. Replacing $B$ by $D$ in $t$ preserves counts, hence primitivity. Theorem~\ref{main} gives inequality. Now $H(W)=E(V)$, so
\[
                  H(D)=E(V\,0000\,V),\qquad H E=E h.
\]
It follows that $H^{n+1}(v_1)=E(h^n(1))$. By primitivity these words exhaust the language in factors. The right half of $E(y)$ is their nested limit and has the language of $E(y)$ by recurrence. Thus $X_H$ is the orbit closure of $E(y)$.

The nonzero runs of $x=e(y)$ and $E(y)$ are $B^\ell$ and $D^\ell$, respectively, with $1\le\ell\le 2j$. These descriptions pass to orbit closures. Zeros have bounded gaps. Starting at each left boundary fixes the tiling by equal lengths. Exchange the tiles and leave the zeros in place. This bounded local rule carries one dense orbit to the other and has the stated inverse. Reflection reverses each run and each tile is palindromic, so the exchange respects $\RR$. Compare the auxiliary-alphabet construction in \cite[Proposition~3.4]{dp}.

\head{Example on four letters}
Write $a=v_1$ and $b=v_2$, so $W=abba$. The columns below have the same length. A site stays at its original position as the two halves change places.
\[
\begin{array}{c@{\quad}c@{\ }c}
 B& uuabba & abbauu\\
 D& abbauu & uuabba
\end{array}
\]
The two $b$'s at offset one in their respective $W$ copies in $B$ both have window $abb$. They must be sent to $a$ and $u$, respectively. Thus one neighbour on either side no longer suffices.

\newpage
\section{Why every conjugacy is accounted for}\label{sec:win}
\head{Branch rays}
A branch pair agrees at all $i\ge0$ and differs at $-1$. Its common future is a branch ray. In $X_s$, take a point and a positive translate agreeing at $0,\ldots,n-1$ by recurrence. Aperiodicity gives a disagreement. Recurrence of the block witnessing that disagreement gives one strictly to the left. Recenter at the last discrepancy before zero, putting it at $-1$. As $n\to\infty$, compactness gives a branch pair.

\head{Forced prefixes}
Call a finite word left special if it occurs after two different letters. In the binary language put $S=00V$. The two $h$-tiles have longest common suffix $S$ with different letters just before it. For each $N$, every sufficiently long left-special word has a prefix $S h(t)$ with $t$ left special of length at least $N$.

By uniform recurrence choose $C$ so that every binary factor of length $C$ contains $0110$. Choose such a marker $01\mid10$ in the last $C$ symbols of the left-special word. At both occurrences the midpoint is a cut. For each occurrence take the tiled segment ending there and starting at a cut strictly before its distinct predecessor. Their longest common suffix is exactly the part of the word up to the cut. Strip the common terminal tile labels $t$. Neither sequence of labels can run out before a differing label is met, since then the shorter expansion would be a suffix of the longer, contrary to the mismatch. The two remaining tiles contribute exactly $S$. The labels immediately before $t$ differ. If $M$ bounds tile lengths, the length up to the cut is at most $|S|+M|t|$ and at least the word length minus $C$. This proves the assertion.

Iteration forces arbitrarily long initial segments of
\[
                  S\,h(S)\,h^2(S)\cdots .
\]
For $e$, choose a new recurrence bound for $0\mid0$. The two visible tiles have empty common suffix. The same argument forces the $e$-image of this ray for every branch pair of $X_s$. A branch ray is therefore unique. Compare the common-suffix method of \cite{yas}.

\head{Classification}
Let $F:X_s\to X_s$ be injective, continuous and shift-commuting. Its output at zero is determined by a uniform finite window. Otherwise a sequence of pairs agreeing on $[-n,n]$ with differing outputs at zero would have a subsequence converging to the same input, contradicting continuity. Thus images of a branch pair are eventually equal on the right. Injectivity leaves a last discrepancy. Choose $a$ to put it at $-1$ under $T^aF$. Uniqueness of the branch ray makes $T^aF(z)$ agree with $z$ for all nonnegative indices of the first point $z$.

Every point is a limit of $T^{n_i}z$ with $n_i\to\infty$ by recurrence. Continuity and commutation give $T^aF=\id$. This is the asymptotic-orbit argument of \cite[Lemma~2.2]{cqy}. Composing a map between our systems with $\Phi$ or $\Phi^{-1}$ on the appropriate side reduces it to this case. Aperiodicity gives uniqueness of the exponent. As $\RR T^k=T^{-k}\RR$, commuting with $\RR$ forces $2k=0$.

\head{The obstruction inside a tile}
For $r\ge2$ index $W$ by $0,\ldots,2r-1$, padding by $u$ outside. At offset $i$ in its two copies in $B$, the outputs are $W_{i+2}$ and $W_{i-2}$. In $D$ their order reverses. They differ since at most one index is outside, and distinct equal-symbol positions inside sum to the odd number $2r-1$, whereas these indices sum to $2i$. For a window $[-m,n]$ containing zero with $m+n<2r$, take $i=m$ in each copy. Both input windows fit entirely inside $W$ and coincide. The required outputs disagree. This leaves intervals missing zero to be excluded.

\newpage
\section{The exact window in either direction}
\head{Sufficiency for $r\ge2$}
Assume $m+n\ge2r$. A zero stays zero. At a $v_i$, one neighbour on either available side determines the position within $W$. Indeed the two occurrences of $v_i$ in $W$ have different successors and different predecessors, including at the doubled $v_r$ and the endpoints $v_1$. At an external edge the next symbol outside $W$ belongs to $\{0,u,v_1\}$ and cannot imitate the inward $v_2$.

At offset $i$ at least one of the two tests, $i+1$ places left or $2r-i$ places right, is available. Missing both would give $m+n\le 2r-1$. In $B$, the outside of one $W$ on the tested side is $u$ and that of the other is $v_1$. In $D$, the inner boundary gives $u$ and the outer boundary gives either $0$ or $v_1$. This determines which copy is being read.

At a $u$, if both flanks have length at least two, the direction and distance to the nearest $v$-letter specify the position among the four $u$'s of the tile. Otherwise one flank has length at least three. Looking left suffices by reflection. Three preceding $u$'s identify the last position of a run of four. Otherwise count the preceding $u$'s up to the first other symbol. In $D$ the run always has length four. In a concatenation of $B$'s a run after $0$ starts with the initial pair of a tile, and one after a $v$ starts with the terminal pair. These data determine the position in each case.

\head{The ternary exception}
For $r=1$ the same local rule works both ways. Fix $0$, send $v$ to $u$, and send $u$ to $v$ precisely when neither neighbour is $v$, leaving it $u$ otherwise. Check this on $uuvvuu$ and $vuuuuv$, including each possible join. Three preceding symbols suffice by the same run count at $u$. Three following symbols suffice by reflection. Two predecessors alone fail. In $BB$ the identical triples $uuu$ starting at indices $4,5$ have different final outputs in $DD$. In $D$ use indices $1,2$ and read the outputs in $B$. Reverse the test for two successors. Subintervals fail as well.

\head{Why the window must include the site}
We have proved that each of $\Phi,\Phi^{-1}$ can read from the current site to the right, without any past. Hence the image of a branch pair agrees at every nonnegative index. Agreement also at $-1$ would, by the inverse right-looking rule, contradict the original discrepancy. We therefore have corresponding branch pairs on both sides. Shift to put the discrepancy at $0$. No interval wholly in the strict future suffices. Reflection excludes the strict past.

\head{Recentering}
Reading $(T^k\Psi)(z)_0$ from $[L,U]$ is equivalent, by translation, to reading $\Psi(z)_0$ from $[L-k,U-k]$. Taking $L=-R,U=R$ requires $|k|\le R$. For $r\ge2$ the remaining test is $2R\ge 2r$. For $r=1$ the window at $R=1$ works at $k=0$ and fails at $|k|=1$. At $R\ge2$ every $|k|\le R$ works. This proves Theorem~\ref{dynamics}. \hfill$\square$

\head{Counting the minimisers}
For $d\ge4$ there are exactly $2d-3$ minimisers in each direction, indexed by $-(d-2),\ldots,d-2$. For $d=3$ there is only one. More generally there are $2R+1$ maps of radius at most $R$ whenever $R\ge d-2$, except at $(d,R)=(3,1)$, where the count is one. The inverse has the same radius, since its index is $-k$.

\head{No past in either direction}
A rule using $[0,n]$ must have $k\ge0$. Imposing this on its inverse gives $-k\ge0$, hence the aligned exchange is unique. Its least such $n$ is $3$ for $d=3$ and $2(d-2)$ otherwise.

\newpage
\section{Changing the class P target}
\head{A radius-one alternative}
For every $d\ge5$ a different primitive class P target on the same number of letters admits a conjugacy of radius one in both directions. This is optimal for that alphabet size by the letter-projection bound in \S6, applied to a hypothetical radius-zero map or its inverse, since an onto letter map here is a permutation. For $d=4$ the construction below uses one extra letter. We do not know if four suffice at radius one.

Suppose $r=d-2\ge3$. Write $X=v_1$, $Z=v_2$, $Y'=v_3$ and $U=u$. Put $L=v_4\cdots v_r$ (empty at $r=3$) and
\[
 M=ZZL\rev L ZZ,\qquad P=XUU M Y'Y' M UU X.
\]
Define $p(0)=0$, $p(1)=P$, and let
\[
 \begin{aligned}
 G(0)&=p(h(0)), &G(X)&=P, &G(U)&=G(Z)=0,\\
 G(Y')&=00P00, &G(v_i)&=00 &&(i\ge4).
 \end{aligned}
\]
The images are palindromes and $|P|=|B|$. Since $|M|=2r-2$ and $G(M)=0^{4r-8}$, one obtains $G(XUUMY')=P0^{4(r-1)}P00$. Thus $G(P)=p(h(1))$, and $G p=p h$. Every symbol reaches $0$ and $G(0)$ contains the full alphabet including $0$, so $G$ is primitive. As in \S7, iterating $X$ gives the language of the $p$-expansion.

Here touching means adjacency on either side. Fix $0$. Map $u$ to $U$ if it touches $v_1$ and to $X$ otherwise. Map $v_1$ to $U$ if it touches $u$ and to $Y'$ otherwise. Merge $v_2,v_3$ into $Z$ and fix the other letters. Conversely map $X$ to $u$, $Y'$ to $v_1$, and $U$ to $u$ exactly when it touches $X$, to $v_1$ otherwise. Map $Z$ to $v_2$ if it touches $U$ or $Y'$, to $v_3$ otherwise. The inverse fixes $0$ and $v_i$ for $i\ge4$. This works even when $M=Z^4$. At a join the outer letters meet another outer letter or $0$, which leaves both tests unchanged. The matrix has changed, for example at $Z$.

\head{Four source letters}
Write $a=v_1,b=v_2$ and use $\{0,A,B',C,D'\}$ as target. Put $P=AB'ACC D'D' CCAB'A$ and again $p(0)=0,p(1)=P$. Take
\[
 G(0)=p(h(0)),\quad G(A)=AB'A,\quad G(B')=CC D'D' CC,\quad
 G(C)=0,\quad G(D')=00P00.
\]
Since $G(AB'A)=P$ and $G(CCD')=0000P00$, the first half of $P$ maps to $P0000P00$, giving $Gp=ph$ as before. Every symbol reaches $0$, and $P$ occurs in $G(0)$, so the same language argument applies. Send $u$ to $B'$ when touching $a$ and to $A$ otherwise, $a$ to $A$ when touching $u$ and to $D'$ otherwise, and $b$ to $C$. Invert by $B'\mapsto u,C\mapsto b,D'\mapsto a$ and $A\mapsto a$ precisely when touching $C$, otherwise $u$. Both maps fix $0$. This exchanges $uuabbaabbauu$ with $P$ across every join.

\head{Three source letters}
At $d=3$ the projection bound in \S6 rules out radius zero for any three-letter class P target. One neighbour on either side suffices. Alternatively one extra letter suffices for a letter projection. Put $P=abvvba$, $F(0)=P\,00\,P^{2j}\,00\,P$, $F(a)=P$ and $F(b)=F(v)=0$. This primitive palindromic rule intertwines $h$ with the expansion $0\mapsto0$, $1\mapsto P$, as in \S7. Identifying $a,b$ with $u$ projects onto $X_s$. To invert, mark a $u$ by $b$ precisely when it touches $v$, and by $a$ otherwise.

\newpage
\section{Comparison and scope}
\head{All continuous shift-commuting maps}
Any continuous map commuting with the shift between our two systems is onto, since its image is compact, nonempty and invariant and the target is minimal. Composing with the aligned conjugacy in the other direction reduces the problem to a self-map of $X_s$. This aperiodic primitive substitution system is linearly recurrent \cite[Proposition~3.12]{dl}. Durand's coalescence theorem \cite[Corollary~18]{dur} makes that self-map invertible. Theorem~\ref{dynamics} therefore gives the same list even if injectivity is dropped.

Durand and Leroy \cite[Theorems~1.1, 1.3 and 1.4]{dl} give a computable radius bound up to shift and decide factorisation in a much more general setting. Here we compute the exact radius of every shift of one map. For our four-letter pair five distinct shifts attain the minimum of two.

\head{Graham's example}
A related recoding works for the five-letter example of \cite[\S2, Proposition~3]{graham}. In Graham's notation let $h_G$ be the auxiliary substitution, with $h_G(a)=1001$ and $h_G(b)=10101$. Replace $uvvu$ by $ACCA$ and $dvd$ by $ADA$, fixing $0,1$. Denote the resulting expansion of $0,1,a,b$ by $E_G$. Put
\[
 G(A)=1,\quad G(C)=0,\quad G(D)=010,\quad
 G(i)=E_G(h_G(i))\quad(i=0,1).
\]
Every image is palindromic, $G E_G=E_G h_G$, and $G$ is primitive. Indeed, the third iterates of $A,C,D$ see both binary letters and the two kinds of expanded tile, as do those of $0,1$. Thus the $E_G$-image of the $h_G$-fixed ray has the language of $G$.

The forward rule sends $u,d$ to $A$, and $v$ to $D$ if flanked by $d$'s and to $C$ otherwise. The inverse sends $C,D$ to $v$, and $A$ to $u$ or $d$ according as it touches $C$ or $D$. The other neighbour belongs to $\{0,1,A\}$. Both rules fix $0,1$ and pass to orbit closures. This gives a radius-one conjugacy in both directions. No equality of incidence matrices is asserted here.
\begingroup\small
\head{Formal verification}
The proofs use Lean 4.24.0 and \texttt{Std}. In namespace \texttt{Threshold}, \texttt{Specification.\allowbreak original} gives Theorem~\ref{main} and \texttt{sharp} proves the alphabet threshold, including a proof of the binary case within Lean. Theorem~\ref{dynamics} is \texttt{V4.theorem2}. Its public parameters $d,J$ correspond to $d,j$ here. The internal indices are $d-3,j-2$. The two Boolean values select the two directions. The structure \texttt{Direction} includes the classification, inverse identities and reflection condition. The predicate \texttt{Profile} specifies the unique exponent and all determining intervals.

The maps are defined on the full shift, with requirements restricted to the source subshift. Continuity allows a finite window depending on the point and output coordinate. Compactness gives a uniform bound. Alignment means simultaneous occurrence at equal offsets in the two expansions of $h^n(1)$ for every finite window, allowing $n$ to vary. Necessity and sufficiency concern actual two-sided points. The alternative targets in \S10, the coalescence deduction, the extra-letter argument in \S6 and the comparison with Graham above have written proofs. The Lean sources and instructions are available from the author on request.

\par\endgroup
\head{Acknowledgements}
My interest in substitutions grew out of studying \emph{milui} in Kabbalah. One spells out a Hebrew letter by its name, then repeats the process on the resulting letters. I remember with gratitude Amos J.~Wittenberg, of blessed memory, whose work on the Fibonacci pattern in the \emph{milui} of Aleph helped inspire this line of inquiry. This led me to ask what is preserved as the words change.

My hope is that this work may, in some small measure, help to reveal the unity of Hashem (\emph{Yichud Hashem}).

\begingroup\small
\head{Provenance}
Eli Katz directed the investigation. OpenAI models developed the construction, proofs, formalisation and text, and assisted with literature searches and checks. Claude (Anthropic) reviewed the v2 draft and rebuilt its Lean core. It later tested the constructions and the window law of Theorem~\ref{dynamics} in finite cases from the v4 PDF. It did not inspect the Lean proof of Theorem~\ref{dynamics}. This preprint has not been peer reviewed.\par\endgroup

\newpage
\begingroup
\fontsize{10.6pt}{13.6pt}\selectfont

\endgroup
\end{document}